\documentclass[10pt,letterpaper]{article}
\usepackage{lmodern}
\usepackage[margin=0.78in]{geometry}
\usepackage{amsmath,amssymb,bm}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{array}
\usepackage{tabularx}
\usepackage{microtype}
\usepackage{caption}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{fancyhdr}
\newcolumntype{L}{>{\raggedright\arraybackslash}X}
\newcolumntype{P}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcolumntype{R}[1]{>{\raggedleft\arraybackslash}p{#1}}

\begin{document}
\begin{center}
{\Large\bfseries Full-Dimensional Analytical Moving-Basis Complex-Exchange Ehrenfest Dynamics Under Three-Axis Coupling: Field-Free Chiral Torsion, Multi-Tension Reaction-Branching Phase Diagrams, and Real Atomic-Cage Confinement\par}
\vspace{8pt}
{\normalsize\textbf{Rongzhen Dai}\par}
{\small Independent Researcher, Yangzhou, China \quad $|$ \quad ORCID: 0009-0005-7165-0080\par}
\end{center}

\begin{quote}
\small\textbf{Abstract.} Steering bond rearrangement through pre-prepared electronic angular momentum and divergence-free probability currents requires resolving how electron--nuclear back-action operates across all nuclear degrees of freedom, external mechanical tension, atomic-cage confinement, and post-pulse bond scission. We implement, verify, and apply a single-pass analytical all-$3N$ Cartesian moving-atomic-orbital Ehrenfest propagator for global (\texttt{PBE0}) and range-separated (\texttt{CAM-B3LYP}) hybrid real-time time-dependent density functional theory (RT-TDDFT). Combining the four-fold symmetric full- and long-range imaginary-density exact-exchange nuclear gradient with Kohn--Sham, dipole, mechanochemical, and non-stationary complex Pulay forces, our analytical gradients match independent cross-overlap-projected, L\"owdin-reorthonormalized pure-energy finite differences to $4.20\times 10^{-9}$--$3.33\times 10^{-7}\ \mathrm{Ha\,bohr}^{-1}$ across 6-, 12-, and 18-degree-of-freedom (DOF) benchmarks (versus $0.074$--$0.310\ \mathrm{Ha\,bohr}^{-1}$ without Pulay terms). First, in field-free 12-DOF $\mathrm{H_2O_2}$, releasing light-atom coordinates reverses the early-time O--O bifurcation sign relative to a rigid-fragment 1D baseline ($-0.279$ vs $+0.261\ \mathrm{m}\text{\AA}$ at $60\ \mathrm{a.u.}$, with $8.06\times$ larger O--H splitting); under $7.00\ \mathrm{nN}$ tension to $600\ \mathrm{a.u.}$ ($14.5\ \mathrm{fs}$), chiral enantiomers exhibit a same-load dynamical sign reversal to $\pm 5.920\ \mathrm{m}\text{\AA}$ ($+5.812\ \mathrm{m}\text{\AA}$ under joint grid and time-step refinement), whereas planar $C_{2h}$ $\mathrm{H_2O_2}$ holds $|\Delta R_{\rm OO}|\le 2.11\times 10^{-9}\ \mathrm{m}\text{\AA}$ while phase-induced torsion grows $4.78\times$ to $1.293^\circ$. Second, a 6-tension, 112-trajectory post-pulse LiH scan ($\alpha=F^*/F_{\rm crit}\in[0.28,0.66]$) reveals an intermediate high-selectivity window ($\alpha=0.36$--$0.48$, reaching $13/16$ vs $0/16$ outward cleavage, $+81.25$ percentage points, and $8/8$ polarization-swap inversions at $\alpha=0.42$). Third, a controlled 6-DOF $2\times 2$ intervention at pulse turn-off ($72\ \mathrm{a.u.}$) proves that cleavage follows the non-adiabatic electronic density matrix ($+24.62\ \mathrm{mHa}$ inter-branch radial internal-force work difference), whereas trajectories on an unrelaxed static $\pi$ reference curve remain $28.9$--$30.5\ \mathrm{mHa}$ below its barrier maximum ($0/6$ crossings). Fourth, synchronous field and force release yields a $12/12$ positive radial free-flight kinetic-energy difference of $+1.692\pm 0.213\ \mathrm{eV}$. Finally, 18-DOF $\mathrm{LiH@He_4}$ cages enforce exact square-cage nulling, reversible $83.02\ \mathrm{m}\text{\AA}$ elliptical splitting, $\pm 313.7\ \mu\mathrm{Ha}$ host recoil asymmetry, and $+23.0\%$ contrast enhancement in the current-corrected electron localization function.
\end{quote}
\vspace{4pt}
\hrule
\vspace{8pt}

\section*{1. Introduction}

First-principles mixed quantum--classical electron--nuclear dynamics spans ab initio direct Ehrenfest schemes using a three-time-step time-dependent Hartree--Fock integrator \cite{Li2005}, orthogonalization-free time-dependent density functional theory (TDDFT) formalisms for large-scale Born--Oppenheimer ab initio molecular dynamics \cite{Alonso2008}, real-time propagation of electronic wave functions within RT-TDDFT coupled to ionic motion through mean-field classical dynamics \cite{Kolesov2016}, and real-time electronic-structure methods for electron dynamics and ultrafast spectroscopy on attosecond and femtosecond time scales in molecules and materials \cite{Li2020}. Recent software and algorithmic developments (including PySCF-interfaced real-time electronic and spin dynamics packages such as TiDES \cite{Rohan2026}, multitrajectory Ehrenfest (MTEF) sampling frameworks for large-amplitude nuclear motion \cite{Bertschi2026}, and three-dimensional real-space TDDFT simulations of laser-driven closed-loop electron circulation and current reversal in clamped-ion solids \cite{Li2026}) reflect the rapid expansion of real-time electronic-structure methods across molecules and condensed phases. At the same time, methodological analyses highlight both the limitations of single-trajectory mean-field Ehrenfest dynamics for wavepacket decoherence and branching \cite{Wang2020} and the qualitatively incorrect electron dynamics and time-dependent resonant frequencies that can occur under the adiabatic approximation when perturbing the density away from the ground state in RT-TDDFT \cite{Provorse2016}.

The present study extends a three-axis quantum-dynamical control program spanning electric-field polarization timing, mechanical or steric stress, and divergence-free electronic circulation. Complex-conjugate electronic preparations sharing an identical initial charge density, kinetic momentum flux, total energy, and nuclear generalized force diverge dynamically when reversing the relative electronic phase, and reversing a single electric-field component isolates individual electronic-coherence and divergence-free circulation contributions without changing the initial charge density \cite{Dai2026a}. In reduced-dimensional coupled electron--nuclear dissociation models, multi-harmonic field turn-on histories guided by two-time Volterra kernels and closed-loop offset feedback amplify electronic-coherence channel selection while integrated parity-orthogonal quantum-stress relations cross-check cleavage-invisible coherence weights \cite{Dai2026b}. One-dimensional (1D) moving-basis control benchmarks in the present reproducibility suite further confirm that removing artificial harmonic traps lowers finite-Gaussian-basis initial density-derivative commutator residuals $\|\Delta\dot{\rho}(0)\|_{L^1}$ from $O(10^{-2}\text{--}10^{-1})$ to double-precision roundoff scale in unconfined \texttt{def2-SVP} diatomics ($1.76\times 10^{-15}$ on LiH and $1.08\times 10^{-14}$ on HF, rising to $2.58\times 10^{-7}$ in LiH \texttt{def2-QZVP} and $1.65\times 10^{-7}$ in HF \texttt{def2-TZVP}, distinct from both exact analytical zero and confined atomic cages in Section 3.4).

Extending low-dimensional benchmarks to full three-dimensional (3D) polyatomic dynamics, multi-tension reaction-branching phase diagrams, causal post-pulse mechanism attribution, and explicit atomic cages requires resolving five concrete methodological and physical challenges:

\begin{enumerate}
\item \textbf{Independently Verified Analytical All-$3N$ Complex-Exchange Moving-Basis Forces for Global and Range-Separated Hybrids.} Moving-Gaussian-basis Ehrenfest nuclear forces with imaginary-density coupling and non-stationary Pulay terms have been derived for pure semilocal functionals \cite{Wang2011}, time-dependent projector-augmented-wave discretizations \cite{Ojanpera2012}, two-component spinor dynamics \cite{Ding2015}, and periodic nuclear--electronic orbital Lagrangians \cite{Xu2024}. Deploying single-pass analytical all-$3N$ forces for non-stationary complex densities $P=P_R+iP_I$ in Gaussian-basis global (\texttt{PBE0}) and range-separated (\texttt{CAM-B3LYP}) hybrids requires deriving and sign-calibrating the full- and long-range imaginary-density exact-exchange nuclear gradient $\partial E_{K_I}/\partial\mathbf{R}_A$, avoiding cached full-range two-electron integral reuse across range-separated operator contexts, and validating the complete force law against an \textit{independent} pure-energy finite difference (via cross-overlap orbital projection and L\"owdin re-orthonormalization) rather than canceling Pulay terms identically.
\item \textbf{Full-Dimensional Mode Coupling, Rigid-Fragment Sign Reversal, and Long-Time Tensioned $\mathrm{H_2O_2}$ Dynamics.} Recent ab initio polaritonic studies have examined non-equilibrium optical-cavity pumping of electronic molecular excitations \cite{ElMoutaoukal2026}. Freeing all $3N=12$ Cartesian coordinates in cavity-free $\mathrm{H_2O_2}$ tests how zero-field electronic circulation partitions among heavy-atom O--O stretching, light-atom O--H recoil, and pseudoscalar dihedral torsion---including why releasing H atoms reverses the sign of $\Delta R_{\rm OO}$ relative to a rigid-OH 1D projection, whether conjugate HOMO/LUMO phases on planar achiral \textit{trans}-$\mathrm{H_2O_2}$ ($180^\circ$, $C_{2h}$) drive opposite-handed torsion without optical cavities, and how zero-field chiral circulation evolves under sustained O--O mechanical tension ($T=600\ \mathrm{a.u.}=14.5\ \mathrm{fs}$).
\item \textbf{Multi-Tension Reaction-Branching Selectivity Scans, Controlled Causal Interventions, and Free-Flight Fragment Energetics.} External mechanochemical forces modify chemical reaction pathways and selectivity by coupling directly to nuclear coordinates \cite{Stolar2026}. Coupling conservative mechanochemical tension ($V_{\rm mech}=-F_{\rm mech}\|\mathbf{R}_B-\mathbf{R}_A\|$) with deterministic stratified Wigner phase-space ensembles requires: (a) independently simulated early-time polarization-swap trajectories ($T=240\ \mathrm{a.u.}$); (b) \textbf{extended-horizon opposite-fate reaction branching} after finite-pulse turn-off ($E\equiv 0$ for $t\ge 72\ \mathrm{a.u.}$) across a 6-tension selectivity scan spanning sub-threshold onset, an intermediate high-selectivity window, and high-load two-branch saturation; (c) a \textbf{controlled 6-DOF $2\times 2$ factorial intervention at $t_{\rm off}=72\ \mathrm{a.u.}$} isolating non-adiabatic post-pulse electronic evolution and dynamical force work from pulse-window nuclear kinematics at fixed dimensionality and pulse schedule; and (d) \textbf{zero-field, zero-force finite-distance radial free-flight fragment kinetic-energy differences} ($\Delta\mathrm{KER}_{\rm free}$) evaluated after synchronously extinguishing both field and tension.
\item \textbf{Replacing Artificial Harmonic Traps with Explicit Moving Atomic Cages.} Surrounding LiH with four moving closed-shell He atoms (18 nuclear DOFs) tests whether physical host anisotropy lifts $\pi$-orbital degeneracy, activates single-axis field control with exact $90^\circ$ rotation reversal and $C_{4v}$ square-cage nulling, transfers branch-asymmetric recoil energy to the host nuclei, and remains consistent between \texttt{PBE0} and \texttt{CAM-B3LYP}.
\item \textbf{Real-Time Multi-Framework Descriptor Benchmarking.} Real-space chemical bonding and electron-localization diagnostics span interatomic electronic charge-density accumulation and quantum stress tensors in the quantum theory of atoms in molecules \cite{Bader1991}, time-dependent electron localization functions (ELF) incorporating paramagnetic probability currents \cite{Burnus2005}, and electronic-localization indicators in nonequilibrium and cavity-coupled quantum matter \cite{Nourmofidi2026}. Synchronized 18-DOF conjugate trajectories enable direct comparison of geometric-midpoint electron density (as a fixed-point real-space interatomic density proxy), static versus current-corrected ELF, axial quantum stress, and orbital angular momentum along identical moving-nuclei paths.
\end{enumerate}

Here we address all five challenges within a unified reproducible framework. Section 2 formulates the global and range-separated analytical all-$3N$ moving-AO force law, its cross-overlap-projected pure-energy finite-difference verification, per-protocol ensemble parameters, and the 6-DOF post-pulse causal intervention design. Sections 3.1--3.5 present the five benchmark investigations, Section 4 delineates physical and numerical scope boundaries, and Section 5 summarizes our conclusions.

\section*{2. Theory and Analytical All-$3N$ Moving-Basis Methodology}
\subsection*{2.1 Complex-Density Global and Range-Separated Hybrid RT-TDDFT in Moving Gaussian Orbitals}
Consider a closed-shell $N_e$-electron molecule with $N$ nuclei at Cartesian positions $\mathbf{R}=\{\mathbf{R}_A\}_{A=1}^N$ and velocities $\mathbf{V}=\{\mathbf{V}_A\}_{A=1}^N$, expanded in atom-centered real Gaussian atomic orbitals $\{\chi_\mu(\mathbf{r};\mathbf{R})\}_{\mu=1}^{N_{\rm AO}}$ with overlap matrix $S_{\mu\nu}(\mathbf{R})=\langle\chi_\mu|\chi_\nu\rangle$. In the L\"owdin-orthonormalized representation $P_o(t)=S^{1/2}P(t)S^{1/2}$ with complex AO density matrix $P(t)=P_R(t)+iP_I(t)$ ($P_R^T=P_R$, $P_I^T=-P_I$), the moving-basis Liouville--von Neumann equation reads \cite{Wang2011}

\begin{equation*}
i\frac{dP_o}{dt} = \bigl[F_o(P,\mathbf{R},t) - iA(\mathbf{R},\mathbf{V}),\, P_o(t)\bigr],
\tag{1}
\end{equation*}
where $F_o = S^{-1/2}F_{\rm AO}S^{-1/2}$ and the skew-Hermitian basis-motion connection $A(\mathbf{R},\mathbf{V})=-A^T(\mathbf{R},\mathbf{V})$ is constructed for arbitrary $3N$ nuclear velocities via (denoting electronic-coordinate differentiation by $\partial_\alpha \equiv \partial/\partial r_\alpha$, so $\partial\chi_\nu/\partial R_{A,\alpha} = -\partial_\alpha\chi_\nu$ for $\nu \in A$)

\begin{equation*}
A(\mathbf{R},\mathbf{V}) = S^{-1/2}D_{\rm tot}S^{-1/2} - \dot{S}^{1/2}S^{-1/2}, \qquad (D_{\rm tot})_{\mu\nu} = \langle\chi_\mu|\dot{\chi}_\nu\rangle = -\sum_{\alpha\in\{x,y,z\}} \langle\chi_\mu|\partial_\alpha\chi_\nu\rangle\, V_{A(\nu),\alpha}.
\tag{2}
\end{equation*}
For real Gaussian AOs, $\langle\chi_\mu|\partial_\alpha\chi_\nu\rangle = \langle\partial_\alpha\chi_\nu|\chi_\mu\rangle$ equals the $(\nu,\mu)$ transpose entry of PySCF's \texttt{int1e\_\allowbreak ipovlp} integral $\langle\partial_\alpha\chi_\mu|\chi_\nu\rangle$, $\dot{S}=D_{\rm tot}+D_{\rm tot}^T$, and $(U^T\dot{S}^{1/2}U)_{pq}=(U^T\dot{S}U)_{pq}/(\sqrt{s_p}+\sqrt{s_q})$ in the eigenbasis $S=U\operatorname{diag}(s_p)U^T$.

For a range-separated hybrid functional with short-range exact-exchange fraction $c_{\rm hyb}$, asymptotic long-range fraction $\alpha_{\rm RSH}$, and range-separation parameter $\omega$ (reducing to global hybrid \texttt{PBE0} at $\omega=0$, $c_{\rm hyb}=0.25$, and to \texttt{CAM-B3LYP} at $\omega=0.33$, $c_{\rm hyb}=0.19$, $\alpha_{\rm RSH}=0.65$), the AO Fock matrix separates into real symmetric and purely imaginary skew-symmetric blocks:

\begin{equation*}
F_{\rm AO}(P,\mathbf{R},t) = \underbrace{H_{\rm core}(\mathbf{R}) + \mathbf{E}(t)\cdot\mathbf{r}(\mathbf{R}) + V_{\rm eff}^{\rm RKS}[P_R]}_{F_R} + i\underbrace{\left(-\frac{1}{2}c_{\rm hyb}K[P_I] - \frac{1}{2}(\alpha_{\rm RSH}-c_{\rm hyb})K^{\rm LR}_\omega[P_I]\right)}_{F_I},
\tag{3}
\end{equation*}
where, in Mulliken $(1,1|2,2)$ notation, $K_{\mu\nu}[P_I]=\sum_{\lambda\sigma}(\mu\lambda|\sigma\nu)(P_I)_{\lambda\sigma}$ and $K^{\rm LR}_{\omega,\mu\nu}[P_I]=\allowbreak\sum_{\lambda\sigma}(\mu\lambda|\allowbreak \operatorname{erf}(\omega r_{12})/r_{12}|\allowbreak\sigma\nu)\allowbreak(P_I)_{\lambda\sigma}$. Because PySCF's SCF driver caches full-range ($\omega=0$) two-electron integrals in \texttt{mf.\_eri} for small basis sets upon calling \texttt{mf.get\_veff}---which would otherwise cause subsequent \texttt{with mol.with\_\allowbreak range\_\allowbreak coulomb(\allowbreak omega):} \texttt{mf.get\_k(...)} calls on the same SCF instance to reuse $\omega=0$ integrals---all full- and long-range complex-exchange contractions are evaluated statelessly via \texttt{scf.hf.get\_jk(\allowbreak mol, P\_I,\allowbreak\ hermi=2,\allowbreak\ with\_j=False,\allowbreak\ with\_k=True)[1]}. The imaginary-density exact-exchange energy is

\begin{equation*}
E_{K_I}[P_I,\mathbf{R}] = +\frac{1}{4}c_{\rm hyb}\operatorname{Tr}\bigl(P_I K[P_I]\bigr) + \frac{1}{4}(\alpha_{\rm RSH}-c_{\rm hyb})\operatorname{Tr}\bigl(P_I K^{\rm LR}_\omega[P_I]\bigr),
\tag{4}
\end{equation*}
yielding the total potential energy

\begin{equation*}
E_{\rm pot}(P,\mathbf{R},t) = E_{\rm elec}^{\rm RKS}[P_R,\mathbf{R},t] + E_{K_I}[P_I,\mathbf{R}] + E_{\rm nuc}(\mathbf{R}) - \sum_{A=1}^N Z_A\mathbf{E}(t)\cdot\mathbf{R}_A + V_{\rm mech}(\mathbf{R}).
\tag{5}
\end{equation*}

\subsection*{2.2 Exact Analytical All-$3N$ Cartesian Moving-AO Ehrenfest Force}
In Lagrangian formulations of Ehrenfest dynamics with atom-centered basis functions, the classical-nucleus equations of motion include bra-ket terms depending on the velocity of the basis functions that guarantee momentum conservation \cite{Xu2024}. Standard moving-AO Ehrenfest implementations omit these antisymmetric basis-connection (Berry-curvature) velocity forces $\mathbf{F}^{\rm Berry}=\boldsymbol{\Omega}\mathbf{V}$, retaining the instantaneous potential gradient and non-stationary Pulay basis-gradient forces. Because $(\mathbf{V}^T\boldsymbol{\Omega}\mathbf{V})^T=\mathbf{V}^T\boldsymbol{\Omega}^T\mathbf{V}=-\mathbf{V}^T\boldsymbol{\Omega}\mathbf{V}$ implies $\mathbf{V}^T\boldsymbol{\Omega}\mathbf{V}\equiv 0$ identically in any dimension (verified symbolically in \texttt{verify\_504\_symbolic\_v12.py}), Berry-curvature velocity forces perform zero mechanical work; consequently, total-energy conservation tests the consistency between potential gradients and Pulay forces ($\operatorname{Re}\operatorname{Tr}(F_{\rm AO}\dot{P})+\mathbf{F}^{\rm Pulay}\cdot\mathbf{V}\equiv 0$) rather than bounding $\mathbf{F}^{\rm Berry}$. Within this standard moving-AO Ehrenfest approximation, the single-pass all-$3N$ force law for arbitrary non-stationary complex densities reads

\begin{equation*}
F_{A,\alpha}^{\rm Ehr} = -\left.\frac{\partial E_{\rm pot}(P,\mathbf{R},t)}{\partial R_{A,\alpha}}\right|_{P} + F_{A,\alpha}^{\rm Pulay}(P,\mathbf{R},t),
\tag{6}
\end{equation*}
comprising five analytical contributions: (1) real-density Kohn--Sham gradients including Becke-grid weight response (\texttt{grad\_\allowbreak elec} with \texttt{grid\_\allowbreak response=True} and \texttt{mo\_\allowbreak energy=0} on the spectral decomposition of $P_R$) plus nuclear--nuclear repulsion; (2) the four-fold symmetric analytical full- and long-range imaginary-density exact-exchange nuclear gradient evaluated in Mulliken $(1,1|2,2)$ notation via \texttt{int2e\_\allowbreak ip1} and \texttt{with mol.with\_\allowbreak range\_\allowbreak coulomb(\allowbreak omega):} \texttt{mol.intor(\allowbreak 'int2e\_ip1')}:

\begin{equation*}
\frac{\partial E_{K_I}}{\partial R_{A,\alpha}} = -\sum_{\mu\in A}\sum_{\nu\lambda\sigma}(P_I)_{\nu\mu}\left[c_{\rm hyb}\bigl(\partial_\alpha\chi_\mu\chi_\lambda\big|\chi_\sigma\chi_\nu\bigr) + (\alpha_{\rm RSH}-c_{\rm hyb})\left(\partial_\alpha\chi_\mu\chi_\lambda\middle|\frac{\operatorname{erf}(\omega r_{12})}{r_{12}}\middle|\chi_\sigma\chi_\nu\right)\right](P_I)_{\lambda\sigma},
\tag{7}
\end{equation*}
where the four equivalent index derivatives cancel the $1/4$ prefactor of Eq.\ (4), and nuclear-center differentiation ($\partial/\partial R_{A,\alpha} = -\partial/\partial r_\alpha$ on electronic-coordinate derivative integrals \texttt{int2e\_\allowbreak ip1}) fixes the overall minus sign for both full-range and long-range terms (matching numerical nuclear differentiation to $1.39\times 10^{-12}\ \mathrm{Ha\,bohr}^{-1}$ in \texttt{PBE0} and $8.79\times 10^{-12}\ \mathrm{Ha\,bohr}^{-1}$ in \texttt{CAM-B3LYP}); (3) external electric-dipole AO derivatives via \texttt{int1e\_\allowbreak irp}; and (4) conservative pairwise mechanochemical tension $\mathbf{F}^{\rm mech}_{B}=-\mathbf{F}^{\rm mech}_{A}=F_{\rm mech}(t)\hat{\mathbf{u}}_{AB}$. Component (5) contributes the non-stationary complex Pulay basis-gradient force in moving atom-centered orbitals \cite{Wang2011,Ojanpera2012}:

\begin{equation*}
F_{A,\alpha}^{\rm Pulay} = 2\operatorname{Re}\operatorname{Tr}\!\left(D_{A,\alpha}^T S^{-1} F_{\rm AO} P\right) = -2\sum_{\nu\in A}\bigl(\langle\partial_\alpha\chi|\chi\rangle W\bigr)_{\nu\nu}, \qquad W = \operatorname{Re}\!\left(S^{-1}F_{\rm AO}P\right),
\tag{8}
\end{equation*}
where $(D_{A,\alpha})_{\mu\nu} \equiv \langle\chi_\mu|\partial\chi_\nu/\partial R_{A,\alpha}\rangle = -\delta_{A(\nu),A}\langle\partial_\alpha\chi_\nu|\chi_\mu\rangle$ and $\langle\partial_\alpha\chi|\chi\rangle_{\mu\nu} \equiv \langle\partial_\alpha\chi_\mu|\chi_\nu\rangle$.

\subsection*{2.3 Cross-Overlap-Projected Finite-Difference Verification and Ensemble Protocols}
Differentiating $E_{\rm pot}(P,\mathbf{R},t)$ at fixed AO density matrix $P$ tests only $-\partial E_{\rm pot}/\partial R_{A,\alpha}|_{P}$ and leaves $F^{\rm Pulay}$ unverified. We therefore test Eq.\ (6) against a \textbf{pure-energy central finite difference} across all $3N$ nuclear coordinates. Given a non-stationary complex occupied orbital block $C_{\rm occ}(\mathbf{R}_0)$ satisfying $C_{\rm occ}^\dagger S(\mathbf{R}_0) C_{\rm occ} = I_{N_{\rm occ}}$, at each displaced geometry $\mathbf{R}_\pm = \mathbf{R}_0 \pm \delta R\,\mathbf{e}_{A,\alpha}$ ($\delta R = 10^{-4}\ \mathrm{bohr}$) we parallel-transport the occupied subspace onto the displaced AO span via the cross-overlap matrix $S_{\pm,0} = \langle\chi(\mathbf{R}_\pm)|\chi(\mathbf{R}_0)\rangle$:

\begin{equation*}
C_{\rm raw}(\mathbf{R}_\pm) = S(\mathbf{R}_\pm)^{-1} S_{\pm,0}\, C_{\rm occ}(\mathbf{R}_0), \qquad
C_{\rm orth}(\mathbf{R}_\pm) = C_{\rm raw}\bigl(C_{\rm raw}^\dagger S(\mathbf{R}_\pm) C_{\rm raw}\bigr)^{-1/2}.
\tag{9}
\end{equation*}
Forming the idempotent displaced density $P_{\rm orth}(\mathbf{R}_\pm) = 2\,C_{\rm orth} C_{\rm orth}^\dagger$ ($\|P_{\rm orth}S(\mathbf{R}_\pm)P_{\rm orth}-2P_{\rm orth}\|_{\max}\le 1.01\times 10^{-12}$) and evaluating $F_{A,\alpha}^{\rm FD} = -[E_{\rm pot}(P_{\rm orth}(\mathbf{R}_+),\mathbf{R}_+) - E_{\rm pot}(P_{\rm orth}(\mathbf{R}_-),\mathbf{R}_-)]/(2\delta R)$ with no analytical Pulay term added to the finite-difference side reproduces the full analytical force decomposition $-\partial E_{\rm pot}/\partial R_{A,\alpha}|_{P} + F_{A,\alpha}^{\rm Pulay}$ to first order in $\delta R$ (differing from fixed-$P_o$ differentiation without parallel transport, and subject only to $O(\delta R^2)$ projection curvature and Becke-grid quadrature discretization). As shown in \textbf{Table 1}, omitting $F^{\rm Pulay}$ yields errors of $0.074$--$0.310\ \mathrm{Ha\,bohr}^{-1}$, whereas Eq.\ (6) agrees with the projected pure-energy finite difference across 6-, 12-, and 18-DOF benchmarks in both \texttt{PBE0} and \texttt{CAM-B3LYP} to \textbf{$4.20\times 10^{-9}$--$3.33\times 10^{-7}\ \mathrm{Ha\,bohr}^{-1}$} (relative error $\le 2.05\times 10^{-6}$). Dynamical step-size refinement on field-free 12-DOF chiral $\mathrm{H_2O_2}$ (\texttt{PBE0}, $T=12.0\ \mathrm{a.u.}$, $\Delta t_e = 0.05\ \mathrm{a.u.}$) confirms smooth microhartree energy conservation: $\max|\Delta E_{\rm tot}| = 1.002\times 10^{-6}$, $8.693\times 10^{-7}$, and $8.303\times 10^{-7}\ \mathrm{Ha}$ at $\Delta t_{\rm nuc} = 0.40, 0.20, 0.10\ \mathrm{a.u.}$

\begin{table}[htbp]
\centering
\caption*{\textbf{Table 1.} All-$3N$ analytical force verification against cross-overlap-projected, L\"owdin-reorthonormalized pure-energy central finite differences Eq.\ (9) ($\delta R = 10^{-4}\ \mathrm{bohr}$, non-stationary complex densities under 3D electric fields and mechanical tension, PySCF 2.15.1, \texttt{def2-SVP}, Becke grid level 3; chiral $\mathrm{H_2O_2}$ test geometry $R_{\rm OO}=1.452\ \text{\AA}$, $R_{\rm OH}=0.965\ \text{\AA}$, $\theta_{\rm OOH}=100.0^\circ$, $\phi_0=+111.5^\circ$). All force magnitudes and errors in $\mathrm{Ha\,bohr}^{-1}$.}
{\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabularx}{\textwidth}{L r l r r r r r r}
\toprule
System & DOF & Functional & $\max\lvert F^{\rm Ehr}\rvert$ & $\max\lvert F^{\rm Pulay}\rvert$ & Err no Pulay & Fixed-$P$ err & \textbf{Indep.\ proj.\ FD err} & Rel.\ err \\
\midrule
Asymmetric LiH & 6 & \texttt{PBE0} & $0.06208$ & $0.07355$ & $7.35\times 10^{-2}$ & $2.09\times 10^{-10}$ & \textbf{$4.22\times 10^{-9}$} & $6.79\times 10^{-8}$ \\
Asymmetric LiH & 6 & \texttt{CAM-B3LYP} & $0.06282$ & $0.08225$ & $8.23\times 10^{-2}$ & $1.34\times 10^{-10}$ & \textbf{$4.20\times 10^{-9}$} & $6.68\times 10^{-8}$ \\
Chiral $\mathrm{H_2O_2}$ & 12 & \texttt{PBE0} & $0.16520$ & $0.29028$ & $2.90\times 10^{-1}$ & $7.48\times 10^{-9}$ & \textbf{$3.33\times 10^{-7}$} & $2.02\times 10^{-6}$ \\
Chiral $\mathrm{H_2O_2}$ & 12 & \texttt{CAM-B3LYP} & $0.16280$ & $0.30960$ & $3.10\times 10^{-1}$ & $6.38\times 10^{-9}$ & \textbf{$3.33\times 10^{-7}$} & $2.05\times 10^{-6}$ \\
$\mathrm{LiH@He_4}$ cage & 18 & \texttt{PBE0} & $0.08405$ & $0.11235$ & $1.12\times 10^{-1}$ & $4.62\times 10^{-10}$ & \textbf{$5.72\times 10^{-9}$} & $6.81\times 10^{-8}$ \\
$\mathrm{LiH@He_4}$ cage & 18 & \texttt{CAM-B3LYP} & $0.08797$ & $0.12637$ & $1.26\times 10^{-1}$ & $6.02\times 10^{-10}$ & \textbf{$4.85\times 10^{-9}$} & $5.51\times 10^{-8}$ \\
\bottomrule
\end{tabularx}
}
\end{table}

The Python-based PySCF electronic-structure platform exposes modular Python APIs for integral generation, Fock-matrix assembly, and analytical derivative computations in first-principles molecular simulations \cite{Sun2020}. Nuclear coordinates advance via symmetric multi-time-step velocity-Verlet (implemented on top of PySCF 2.15.1) with $n_{\rm sub}$ midpoint-unitary electronic substeps per nuclear step. \textbf{Table 2} lists the basis set, discretization, field schedule, dual-axis waveform coefficients, and deterministic Wigner-grid parameters of all five LiH protocols (\textbf{Protocols A--E}). Dual-axis turn-on envelopes follow $s_\ell(t) = \sin^2(\pi t / 2\tau_{\rm on}) + \sum_{m=1}^{3} c_{\ell,m}\sin(m\pi t / \tau_{\rm on})$ for $t\in[0,\tau_{\rm on}]$ ($\tau_{\rm on}=14.0\ \mathrm{a.u.}$) under the \textit{primary polarization} $(\mathbf{c}_y,\mathbf{c}_z)$, while the \textit{axis-swapped polarization} interchanges transverse components ($\mathbf{c}_y\leftrightarrow\mathbf{c}_z$); field turn-off uses the $C^2$ quintic switch $g(x)=1-10x^3+15x^4-6x^5$. In Protocols B--E, deterministic stratified Wigner grids of size $N_{\rm pairs}$ use quantile radii $r_k = \sqrt{-2\ln(1 - 0.85\,q_k)}$ with $q_k = (k+\frac{1}{2})/N_{\rm pairs}$ ($k=0,\dots,N_{\rm pairs}-1$) and golden-angle phases $\theta_k = 2\pi k/\varphi$ ($\varphi=(1+\sqrt{5})/2$), clipped to protocol-specific inner-wall bounds $R_{\rm clip}$; the subcritical TZVP pilot (Protocol A) uses 8 uniform phase angles ($\theta_k = 2\pi k/8 + 0.31$) with preset radii ($R_0\in[3.118,3.646]\ \mathrm{bohr}$). Because these ensembles are deterministic stratified grids rather than random Monte Carlo samples, outcomes are reported as exact paired counts, conditional ambiguity bounds, sample means and standard deviations, and deterministic axis-swap inversions.

\begin{table}[htbp]
\centering
\caption*{\textbf{Table 2.} Simulation, dual-axis turn-on waveform ($\tau_{\rm on}=14.0\ \mathrm{a.u.}$), and deterministic Wigner-grid specifications across LiH Protocols A--E (\texttt{PBE0}).}
{\scriptsize
\setlength{\tabcolsep}{2.6pt}
\begin{tabularx}{\textwidth}{P{1.05in} P{0.52in} P{0.42in} P{0.44in} P{0.68in} L P{0.94in}}
\toprule
Protocol & Basis / Grid & $\Delta t_{\rm nuc}$ / $n_{\rm sub}$ & $E_0$ (a.u.) & Field \& Load Schedule & Primary Polarization Coefficients $(\mathbf{c}_y;\,\mathbf{c}_z)$ & Stratified Wigner Grid \& Inner Clip $R_{\rm clip}$ \\
\midrule
\textbf{Protocol A} (TZVP pilot) & \texttt{TZVP}/3 & $0.50$/5 & $0.030$ & Held on; $0.96\,F_{\rm crit}$ & $(-0.4673, 0.2581, -0.0569)$; $(0.5624, 0.0446, -0.0975)$ & 8 pairs (uniform $+0.31$, preset $r$), $R_0\in[3.118,3.646]$ \\
\textbf{Protocol B} (early seed) & \texttt{SVP}/3 & $0.60$/6 & $0.035$ & Held on; $1.33\,F_{\rm crit}$ & $(+0.4800, 0.2850, -0.0165)$; $(-0.5187, 0.3007, -0.0317)$ & 16 pairs (golden-angle), $R_{\rm clip}=3.70$ bohr \\
\textbf{Protocol C} (driven surface) & \texttt{SVP}/2* & $0.80$/8 & $0.045$ & Held on; $\alpha=0.7425$ & $(+0.4020, 0.4381, +0.1622)$; $(-0.4592, 0.1864, +0.0281)$ & 12 pairs, $R_{\rm clip}=3.80$ bohr \\
\textbf{Protocol D} (free-flight KER) & \texttt{SVP}/2* & $0.80$/8 & $0.045$ & $E,F\to 0$ on $[660,740]$ & Same as Protocol C & 12 pairs, $R_{\rm clip}=3.80$ bohr \\
\textbf{Protocol E} (post-pulse scan) & \texttt{SVP}/2* & $0.80$/8 & $0.045$ & $E\to 0$ on $[56,72]$, const.\ $F^*$ & Same as Protocol C & 16 pairs ($\alpha=0.42$), 8 pairs/other $\alpha$, $R_{\rm clip}=3.80$ \\
\bottomrule
\end{tabularx}
}
\vspace{1pt}
{\scriptsize *Exact midpoint two-electron integral evaluation at Becke grid level 2, matching direct PySCF \texttt{get\_veff}/\texttt{get\_k} calls to $|\Delta F|=8.88\times 10^{-16}\ \mathrm{Ha\,bohr}^{-1}$ and $|\Delta E|=0.0\ \mathrm{Ha}$.}
\end{table}

\subsection*{2.4 Real-Time Electronic Descriptors and Post-Pulse Causal Intervention Design}
In time-dependent electronic systems carrying probability current $\mathbf{j}(\mathbf{r},t)$, the time-dependent electron localization function includes the paramagnetic current contribution $-|\mathbf{j}|^2/(2\rho)$ in the local kinetic-energy excess \cite{Burnus2005}. Along 18-DOF $\mathrm{LiH@He_4}$ trajectories we evaluate geometric bond-midpoint electron density $\rho_{\rm mid}(t)$, axial quantum stress $\sigma_{xx}$, orbital angular momentum $\mathbf{L}$, and static ($\mathbf{j}\equiv\mathbf{0}$) versus current-corrected ELF:

\begin{equation*}
D_{\rm curr}(\mathbf{r},t) = \tau_+(\mathbf{r},t) - \frac{|\nabla\rho(\mathbf{r},t)|^2}{8\rho(\mathbf{r},t)} - \frac{|\mathbf{j}(\mathbf{r},t)|^2}{2\rho(\mathbf{r},t)}, \qquad \mathrm{ELF}_{\alpha} = \left[1 + \left(\frac{D_\alpha}{D_{\rm UEG}}\right)^2\right]^{-1},
\tag{10}
\end{equation*}
using the closed-shell spin-summed definitions $\tau_+(\mathbf{r},t)=\frac{1}{2}\sum_{\mu\nu}P_{R,\mu\nu}(\nabla\chi_\mu)\cdot(\nabla\chi_\nu)$, $\mathbf{j}(\mathbf{r},t)=\frac{1}{2}\sum_{\mu\nu}P_{I,\mu\nu}[\chi_\mu\nabla\chi_\nu-(\nabla\chi_\mu)\chi_\nu]$, and uniform-electron-gas reference $D_{\rm UEG}(\mathbf{r},t)=\frac{3}{10}(3\pi^2)^{2/3}\rho(\mathbf{r},t)^{5/3}$.

To test whether post-pulse cleavage selectivity in Protocol E ($E\equiv 0$ for $t\ge 72\ \mathrm{a.u.}$) is causally driven by the non-adiabatic electronic state $P_{o,\pm}(72)$ or by nuclear positions and momenta accumulated during the pulse window ($t\le 72\ \mathrm{a.u.}$), we perform an \textbf{exact 6-DOF $2\times 2$ factorial intervention at $t_{\rm off}=72.0\ \mathrm{a.u.}$} across three representative splitting cases (the zero-displacement equilibrium reference, Pair 0, and Pair 2; because these three cases were deterministically selected rather than randomly sampled, $3/3$ characterizes exact case-level causality rather than an ensemble rate). Holding dimensionality, constant tension $F^*$, and integrator identical over $t\in[72,2400]\ \mathrm{a.u.}$, we compare four post-pulse evolutions:
\begin{itemize}
\item \textbf{Condition I (Unmodified full RT-TDDFT):} Restarting $(\mathbf{R}_\pm(72),\mathbf{V}_\pm(72),P_{o,\pm}(72))$ directly, reproducing uninterrupted trajectories at $t=2000\ \mathrm{a.u.}$ to $0.000\ \mathrm{bohr}$.
\item \textbf{Condition II (Unrelaxed static $\pi$ reference surrogate):} Propagating $(\mathbf{R}_\pm(72),\mathbf{V}_\pm(72))$ under 3D central forces on the unrelaxed static $\pi$ curve $E_\pi(R)-F^* R$ constructed by occupying ground-state RKS orbitals with complex $\pi_\pm^2$ weights.
\item \textbf{Condition III (Shared-kinematics RT-TDDFT):} Eliminating all 6-DOF kinematic differences at $t=72\ \mathrm{a.u.}$ by initializing both branches at the mean coordinates and velocities $(\bar{\mathbf{R}}(72),\bar{\mathbf{V}}(72))$ with $P_{o,\pm}(72)$ parallel-transported onto $\bar{\mathbf{R}}(72)$ via Eq.\ (9) ($\|PSP-2P\|_{\max}\le 3.64\times 10^{-15}$).
\item \textbf{Condition IV (Cross-swapped RT-TDDFT):} Pairing $(\mathbf{R}_+(72),\mathbf{V}_+(72))$ with projected $P_{o,-}(72)$ and $(\mathbf{R}_-(72),\mathbf{V}_-(72))$ with projected $P_{o,+}(72)$, so Conditions I and IV exhaust all four nuclear--electronic combinations at fixed dimensionality and pulse history.
\end{itemize}

\section*{3. Results and Discussion}
\subsection*{3.1 Full-$3N$ (12-DOF) Field-Free Chiral Coupling, Rigid-1D Sign Reversal, and Long-Time Tensioned $\mathrm{H_2O_2}$ Dynamics}
Initializing conjugate HOMO/LUMO circulation superpositions $\phi_\pm=(\psi_{\rm HOMO}\pm i\psi_{\rm LUMO})/\sqrt{2}$ in $\mathrm{H_2O_2}$ (\texttt{def2-SVP}, $R_{\rm OO}(0)=1.460\ \text{\AA}=2.759\ \mathrm{bohr}$, $R_{\rm OH}(0)=0.965\ \text{\AA}$, $\theta_{\rm OOH}(0)=100.0^\circ$, $\mathbf{E}(t)\equiv\mathbf{0}$, all $3N=12$ Cartesian coordinates free; chiral $R/S$ enantiomers phase-locked to $L_y(0)=+0.40320\ \hbar$, whereas planar \textit{trans}-$\mathrm{H_2O_2}$ at $\phi_0=180.0^\circ$ lies in the $xz$ plane [$y\equiv 0$, mirror plane $\sigma_h=M_y$] with $\mathbf{L}(0)=\mathbf{0}$ by $C_{2h}$ inversion symmetry) yields the results in \textbf{Table 3} and \textbf{Figure 1}.

\begin{table}[htbp]
\centering
\caption*{\textbf{Table 3.} Field-free 12-DOF moving-basis Ehrenfest benchmarks in $\mathrm{H_2O_2}$ (\texttt{def2-SVP}) across short-time chiral enantiomers ($T=60\ \mathrm{a.u.}$), 4-DOF axial-only motion, planar $C_{2h}$ torsion (\texttt{PBE0} and \texttt{CAM-B3LYP}), and long-time O--O tension stretching ($T=600\ \mathrm{a.u.}=14.5\ \mathrm{fs}$) under standard discretization (Becke level 2, $\Delta t_{\rm nuc}=0.60$, $\Delta t_e=0.10\ \mathrm{a.u.}$) and refined discretization (Becke level 3, $\Delta t_{\rm nuc}=0.40$, $\Delta t_e=0.08\ \mathrm{a.u.}$). Here $\phi_0$ denotes the initial dihedral builder angle, while $\Delta\phi_{\rm HOOH}=\phi_+-\phi_-$ is invariant under $R\leftrightarrow S$ reflection.}
{\scriptsize
\setlength{\tabcolsep}{2.9pt}
\begin{tabularx}{\textwidth}{L l r r r r r r r}
\toprule
$\mathrm{H_2O_2}$ Configuration ($\mathbf{E}\equiv\mathbf{0}$) & Func. & $\phi_0$ ($^\circ$) & $F_{\rm OO}$ (nN) & $T$ (a.u.) & $\bar{R}_{\rm OO}(T)$ (bohr) & $\Delta R_{\rm OO}(T)$ (m$\text{\AA}$) & $\Delta\bar{R}_{\rm OH}$ (m$\text{\AA}$) & $\Delta\phi_{\rm HOOH}(T)$ \\
\midrule
Chiral $R$ (12-DOF, free) & \texttt{PBE0} & $+111.5$ & $0.00$ & $60$ & $2.786$ & \textbf{$-0.27922$} & \textbf{$+2.25058$} & $+0.1296^\circ$ \\
Chiral $S$ (12-DOF, free) & \texttt{PBE0} & $-111.5$ & $0.00$ & $60$ & $2.786$ & \textbf{$+0.27922$} & \textbf{$-2.25058$} & $+0.1296^\circ$ \\
Chiral $R$ (4-DOF, $x$-axis only) & \texttt{PBE0} & $+111.5$ & $0.00$ & $60$ & $2.789$ & $-0.28614$ & $+0.78557$ & $0.0000^\circ$ \\
Planar $C_{2h}$ (12-DOF, free) & \texttt{PBE0} & $180.0$ & $0.00$ & $60/120$ & $2.79/2.86$ & $\le 9.4\times 10^{-13}$ & $\le 2.1\times 10^{-12}$ & $+0.134^\circ / +0.271^\circ$ \\
Planar $C_{2h}$ (12-DOF, free) & \texttt{CAM} & $180.0$ & $0.00$ & $60$ & $2.790$ & $\le 7.0\times 10^{-13}$ & not logged & $|\Delta\phi|=0.1645^\circ$ \\
\textbf{Chiral $R$, $3.30\ \mathrm{nN}$ (std.\ step)} & \textbf{\texttt{PBE0}} & \textbf{$+111.5$} & \textbf{$3.30$} & \textbf{$600$} & \textbf{$4.541$} & \textbf{$+1.23468$} & $-2.05467$ & \textbf{$+1.3600^\circ$} (pk $1.631^\circ$) \\
\textbf{Chiral $S$, $3.30\ \mathrm{nN}$ (std.\ step)} & \textbf{\texttt{PBE0}} & \textbf{$-111.5$} & \textbf{$3.30$} & \textbf{$600$} & \textbf{$4.541$} & \textbf{$-1.23468$} & $+2.05467$ & \textbf{$+1.3600^\circ$} (pk $1.631^\circ$) \\
\textbf{Planar $C_{2h}$, $3.30\ \mathrm{nN}$ (std.\ step)} & \textbf{\texttt{PBE0}} & \textbf{$180.0$} & \textbf{$3.30$} & \textbf{$600$} & \textbf{$4.486$} & \textbf{$-7.74\times 10^{-10}$} & $1.14\times 10^{-10}$ & \textbf{$+0.5895^\circ$} (pk $0.857^\circ$) \\
\textbf{Chiral $R$, $7.00\ \mathrm{nN}$ (std.\ step)} & \textbf{\texttt{PBE0}} & \textbf{$+111.5$} & \textbf{$7.00$} & \textbf{$600$} & \textbf{$4.989$} & \textbf{$+5.91989$} & $-1.35628$ & $+0.2712^\circ$ (pk $1.008^\circ$) \\
\textbf{Chiral $R$, $7.00\ \mathrm{nN}$ (refined)} & \textbf{\texttt{PBE0}} & \textbf{$+111.5$} & \textbf{$7.00$} & \textbf{$600$} & \textbf{$4.989$} & \textbf{$+5.81160$} & $-1.33177$ & $+0.2713^\circ$ (drift $9.89\times 10^{-5}$) \\
\textbf{Chiral $S$, $7.00\ \mathrm{nN}$ (std.\ step)} & \textbf{\texttt{PBE0}} & \textbf{$-111.5$} & \textbf{$7.00$} & \textbf{$600$} & \textbf{$4.989$} & \textbf{$-5.91989$} & $+1.35628$ & $+0.2712^\circ$ (pk $1.008^\circ$) \\
\textbf{Planar $C_{2h}$, $7.00\ \mathrm{nN}$ (std.\ step)} & \textbf{\texttt{PBE0}} & \textbf{$180.0$} & \textbf{$7.00$} & \textbf{$600$} & \textbf{$4.927$} & \textbf{$-2.10\times 10^{-9}$} & $-2.68\times 10^{-10}$ & \textbf{$+1.2931^\circ$} \\
\bottomrule
\end{tabularx}
}
\end{table}

Four physical mechanisms emerge from \textbf{Figure 1} and \textbf{Table 3}:
\begin{enumerate}
\item \textbf{Mode-coupling sign reversal relative to rigid-fragment 1D projection:} When each OH group is constrained to translate rigidly along the O--O axis ($dx_{\rm O}=dx_{\rm H}=\pm 0.5\,dR$) in a 1D control baseline, chiral $R$-$\mathrm{H_2O_2}$ produces $\Delta R_{\rm OO}(60)=+0.2612\ \mathrm{m}\text{\AA}$. At very early time ($t=0.8\ \mathrm{a.u.}$), both the rigid-fragment 1D model and full 12-DOF dynamics share the same initial sign ($+0.000053$ vs $+0.000014\ \mathrm{m}\text{\AA}$ at $L_y=+0.40320\,\hbar$). However, releasing either all four $x$-coordinates independently (4-DOF axial motion, which already permits internal O--H stretching) or all 12 Cartesian DOFs triggers rapid light-atom O--H recoil ($\Delta\bar{R}_{\rm OH}=+0.7856\ \mathrm{m}\text{\AA}$ in 4-DOF and $+2.2506\ \mathrm{m}\text{\AA}$ in 12-DOF, an internal ratio $|\Delta\bar{R}_{\rm OH}|/|\Delta R_{\rm OO}|=8.06\times$ within the 12-DOF $T=60\ \mathrm{a.u.}$ run) and drives $\Delta R_{\rm OO}(t)$ across zero near $t=1.2\ \mathrm{a.u.}$ to $-0.2861$ and $-0.2792\ \mathrm{m}\text{\AA}$ at $T=60\ \mathrm{a.u.}$ Freezing light-atom internal coordinates in 1D models therefore inverts the heavy-atom bifurcation sign.
\item \textbf{Exact enantiomeric parity:} Mirror reflection $M_z$ ($R\leftrightarrow S$) inverts all scalar bond-length splittings ($\Delta R_{\rm OO}$ and $\Delta\bar{R}_{\rm OH}$, mirror sum residual $8.88\times 10^{-16}\ \mathrm{bohr}$ at $T=60\ \mathrm{a.u.}$) while preserving the pseudoscalar dihedral difference $\Delta\phi_{\rm HOOH}$.
\item \textbf{Long-time tensioned O--O stretching, MO character swap, and same-load dynamical sign reversal ($T=600\ \mathrm{a.u.}=14.5\ \mathrm{fs}$):} Along the static O--O curve, the ground-state RKS potential has critical restoring force $F_{\rm crit}^{\rm GS}=0.09173\ \mathrm{a.u.}=7.557\ \mathrm{nN}$ ($R_{\rm eq}=2.685\ \mathrm{bohr}$). On the complex $\mathrm{HOMO}+i\mathrm{LUMO}$ static scan, a dense $0.02\ \mathrm{bohr}$ sweep across $[4.80,5.20]\ \mathrm{bohr}$ tracking the $3\times 3$ cross-geometry AO overlap block over MOs $7,8,9$ reveals an \textbf{MO $7\leftrightarrow 8$ ($\mathrm{HOMO}-1\leftrightarrow\mathrm{HOMO}$) character swap between $5.00$ and $5.02\ \mathrm{bohr}$} ($|O_{7,8}|=0.999022$, $|O_{8,7}|=0.999951$, $|O_{9,9}|=0.999856$, diagonal $|O_{8,8}|=0.000845$, eigenvalue gap $9.65\ \mu\mathrm{Ha}$ at $5.00\ \mathrm{bohr}$). Following the donor orbital by maximum cross-geometry overlap reduces the apparent $5.00\to 5.02\ \mathrm{bohr}$ complex-energy jump from $+30.8645\ \mathrm{mHa}$ to $+0.4454\ \mathrm{mHa}$, confirming that raw orbital-index spikes are labeling artifacts while restoring slopes over $R_{\rm OO}\le 4.9\ \mathrm{bohr}$ remain $\le 2.058\ \mathrm{nN}$. Under sustained $3.30\ \mathrm{nN}$ ($0.040\ \mathrm{a.u.}$) and $7.00\ \mathrm{nN}$ ($0.085\ \mathrm{a.u.}=0.927\,F_{\rm crit}^{\rm GS}$) tension to $T=600\ \mathrm{a.u.}$, $\bar{R}_{\rm OO}$ stretches from $2.759\ \mathrm{bohr}$ to $4.541\ \mathrm{bohr}$ ($2.40\ \text{\AA}$) and $4.989\ \mathrm{bohr}$ ($2.64\ \text{\AA}$). At fixed $7.00\ \mathrm{nN}$ load, chiral $R$-$\mathrm{H_2O_2}$ undergoes a \textbf{same-load dynamical sign reversal} from $-0.2497\ \mathrm{m}\text{\AA}$ ($t=60$) and $-0.4254\ \mathrm{m}\text{\AA}$ ($t=120$) across zero at $t=283.97\ \mathrm{a.u.}$ to \textbf{$+5.9199\ \mathrm{m}\text{\AA}$} at $T=600\ \mathrm{a.u.}$ ($S$ mirror sum residual $7.8\times 10^{-11}\ \mathrm{m}\text{\AA}$; $3.30\ \mathrm{nN}$ similarly crosses zero at $499.49\ \mathrm{a.u.}$ to $\pm 1.2347\ \mathrm{m}\text{\AA}$). Jointly refining the discretization on $R$-$\mathrm{H_2O_2}$ from Becke level 2 ($\Delta t_{\rm nuc}=0.60, \Delta t_e=0.10\ \mathrm{a.u.}$) to Becke level 3 ($\Delta t_{\rm nuc}=0.40, \Delta t_e=0.08\ \mathrm{a.u.}$) shifts the zero crossing by $5.06\ \mathrm{a.u.}$ to $289.03\ \mathrm{a.u.}$, changes $\Delta R_{\rm OO}(600)$ by $1.8\%$ to $+5.8116\ \mathrm{m}\text{\AA}$ (with full-trace energy drift $\max|\Delta E_{\rm tot}|=9.886\times 10^{-5}\ \mathrm{Ha}$ on $+$ and $8.502\times 10^{-5}\ \mathrm{Ha}$ on $-$), and preserves the late-threshold $R_{\rm OO}=4.50\ \mathrm{bohr}$ arrival lead of the $+$ branch ($1.448\ \mathrm{a.u.}$ under standard discretization vs $1.411\ \mathrm{a.u.}$ under refined discretization, whereas thresholds near the $R_{\rm OO}\approx 3.46\text{--}3.48\ \mathrm{bohr}$ branch intersection naturally reverse order).
\item \textbf{Cavity-free planar $C_{2h}$ phase-induced torsion:} On achiral planar \textit{trans}-$\mathrm{H_2O_2}$ ($\phi_0=180^\circ$), $M_y$ mirror conjugacy keeps scalar $|\Delta R_{\rm OO}|\le 2.11\times 10^{-9}\ \mathrm{m}\text{\AA}$ even as $7.00\ \mathrm{nN}$ tension stretches $\bar{R}_{\rm OO}$ to $4.927\ \mathrm{bohr}$, while opposite-handed out-of-plane dihedral torsion grows \textbf{$4.775\times$} from $+0.2708^\circ$ ($T=120\ \mathrm{a.u.}$) to \textbf{$+1.2931^\circ$} ($T=600\ \mathrm{a.u.}$), with zero-field $T=60\ \mathrm{a.u.}$ checks confirming torsion in both \texttt{PBE0} ($+0.1340^\circ$) and \texttt{CAM-B3LYP} ($|\Delta\phi|=0.1645^\circ$).
\end{enumerate}

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/Fig1_All3N_H2O2_ChiralInduction.pdf}
\caption{Field-free 12-DOF moving-basis Ehrenfest dynamics in $\mathrm{H_2O_2}$ ($R_{\rm OO}(0)=1.460\ \text{\AA}$). (a) Short-time ($T=60\ \mathrm{a.u.}$) enantiomeric mirror inversion comparing full 12-DOF motion ($\Delta\bar{R}_{\rm OH}=\pm 2.251\ \mathrm{m}\text{\AA}$, $\Delta R_{\rm OO}=\mp 0.279\ \mathrm{m}\text{\AA}$, ratio $8.06\times$) against 4-DOF $x$-only motion ($\Delta\bar{R}_{\rm OH}=+0.786\ \mathrm{m}\text{\AA}$). (b) Planar $C_{2h}$ phase-induced dihedral torsion growing $4.78\times$ under $7.00\ \mathrm{nN}$ tension from $0.271^\circ$ ($T=120\ \mathrm{a.u.}$) to $1.293^\circ$ ($T=600\ \mathrm{a.u.}$) while $|\Delta R_{\rm OO}|\le 2.11\times 10^{-9}\ \mathrm{m}\text{\AA}$. (c) Long-time ($T=600\ \mathrm{a.u.}=14.5\ \mathrm{fs}$) tensioned O--O stretching ($\bar{R}_{\rm OO}\to 4.99\ \mathrm{bohr}$, right axis) showing same-load sign reversal ($t=284.0$ vs $289.0\ \mathrm{a.u.}$ under standard vs refined discretization), $R/S$ mirror symmetry ($\pm 5.920\ \mathrm{m}\text{\AA}$; refined $R$ check $+5.812\ \mathrm{m}\text{\AA}$, drift $9.89\times 10^{-5}\ \mathrm{Ha}$), and planar null.}
\label{fig:1}
\end{figure}

\subsection*{3.2 Early-Time Mechanochemical Seeding and Axis-Swapped Pulse Verification in LiH}
In LiH, the conjugate $\pi$-circulation pair occupies $|1\sigma^2 1\pi_\pm^2\rangle$ with axial electronic angular momentum $L_x(0)=\pm 2.0000\,\hbar$ ($|\Delta L_x(0)|=4.0000\,\hbar$). Scanning the unrelaxed static $\pi$ reference curve $E_\pi(R)$ constructed from ground-state RKS orbitals yields peak restoring slopes $F_{\rm crit}=0.01145\ \mathrm{a.u.}=0.943\ \mathrm{nN}$ in \texttt{def2-TZVP} and $F_{\rm crit}=0.01630\ \mathrm{a.u.}=1.343\ \mathrm{nN}$ in \texttt{def2-SVP} (\textbf{Figure 2a}). Under Protocol A (\texttt{def2-TZVP}, $0.96\,F_{\rm crit}$, $T=200\ \mathrm{a.u.}$), all $8/8$ Wigner pairs yield positive bond-length splitting (mean $+21.96$, max $+32.28\ \mathrm{m}\text{\AA}$). Under Protocol B (\texttt{def2-SVP}, $F^*=1.789\ \mathrm{nN}=1.33\,F_{\rm crit}$, $T=240\ \mathrm{a.u.}$), all $16/16$ stratified Wigner pairs maintain negative sign coherence (mean $-36.23\ \mathrm{m}\text{\AA}$, extremum $-43.485\ \mathrm{m}\text{\AA}$ on Pair 12; axis-swapped runs on Pairs 0--3 invert $\Delta R(240)$ across a $78.55\ \mathrm{m}\text{\AA}$ span to $\le 1.32\times 10^{-13}\ \mathrm{bohr}$; \textbf{Figure 2c}). An independent 401-step time-series propagation of both primary and axis-swapped polarizations on Pair 0 ($R_0=4.940505\ \mathrm{bohr}$) confirms point-by-point sign inversion ($\Delta R(240)=-35.295$ vs $+35.295\ \mathrm{m}\text{\AA}$, versus $-48.050\ \mathrm{m}\text{\AA}$ from a clamped-nuclei impulse estimate) with early zero crossings at $t=7.020, 11.751, 18.391\ \mathrm{a.u.}$ and maximum swap residual \textbf{$3.29\times 10^{-14}\ \mathrm{bohr}$} (\textbf{Figure 2b}).

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/Fig2_Mechanochem_Wigner_LiH.pdf}
\caption{Confinement-free mechanochemical tension and early-time Wigner ensemble survival in LiH. (a) Unrelaxed static $\pi$ reference restoring slopes $dE_\pi/dR$ in \texttt{PBE0/def2-SVP} and \texttt{def2-TZVP}. (b) Full 401-step time-series comparison of independently simulated primary and axis-swapped pulses on Pair 0 (Protocol B, max swap residual $3.29\times 10^{-14}\ \mathrm{bohr}$; zero crossings at $7.020, 11.751, 18.391\ \mathrm{a.u.}$). (c) 32-trajectory stratified Wigner ensemble at $T=240\ \mathrm{a.u.}$ ($16/16$ sign coherence, mean $-36.23\ \mathrm{m}\text{\AA}$).}
\label{fig:2}
\end{figure}

\subsection*{3.3 Multi-Tension Reaction-Branching Phase Diagram, 6-DOF Causal Intervention, and Free-Flight KER}
We next examine finite-horizon bond-scission selectivity after pulse extinction, post-pulse causal attribution, and zero-field/zero-force fragment energetics across Protocols C--E (\textbf{Tables 4--5} and \textbf{Figure 3}):

\begin{enumerate}
\item \textbf{Extended-horizon branching at $\alpha=0.42$ (Protocol E, $F^*=0.564\ \mathrm{nN}$, $E\equiv 0$ for $t\ge 72\ \mathrm{a.u.}$, $T_{\max}=4500\ \mathrm{a.u.}=108.8\ \mathrm{fs}$).} Trajectories are classified using finite-horizon history rules: \textit{cleaved} (\texttt{C}) if $R(T_{\rm end}) > R_{\rm cleave} = \max(R_{\rm TS}+\Delta R_{\rm clv}, 10.5\ \mathrm{bohr})$ and radial velocity $v_r(T_{\rm end}) > +0.0015\ \mathrm{a.u.}$ ($\Delta R_{\rm clv}=2.0\ \mathrm{bohr}$ baseline); \textit{bound} (\texttt{B}) if after $t > t_{\rm off}+20\ \mathrm{a.u.}$ the bond moves outward ($v_r>0$), subsequently turns back below $v_{\rm turn}$ ($-0.0005\ \mathrm{a.u.}$ baseline), and either satisfies $R_{\max} < R_{\rm TS}+0.5\ \mathrm{bohr}$ or returns below $6.5\ \mathrm{bohr}$ after a full oscillation; and \textit{ambiguous} (\texttt{?}) otherwise. Here we denote a conjugate pair in which the $+$ branch cleaves and the $-$ branch turns back as a \textit{forward opposite-fate pair} \texttt{(C,B)}, and the reverse outcome as \texttt{(B,C)}. Propagating all 32 trajectories at $\alpha=0.42$ up to $T_{\max}=4500\ \mathrm{a.u.}$ with deterministic early stopping upon meeting classification thresholds (only $5/32$ branches reach the $4500\ \mathrm{a.u.}$ cap; field-off energy drift $\le 2.93\times 10^{-5}\ \mathrm{Ha}$) resolves \textbf{$29/32$ trajectories ($90.6\%$)} (\textbf{Figure 3a}):
\begin{itemize}
\item \textit{Baseline counts and conditional ambiguity bounds:} The $+$ branch yields \textbf{$13/16$ ($81.25\%$) cleaved}, $1/16$ bound (Pair 13), and $2/16$ ambiguous (Pair 1$+$ turned back from $10.607\ \mathrm{bohr} < R_{\rm TS}$ at $t=4273\ \mathrm{a.u.}$; Pair 6$+$ passed $R_{\rm TS}$ outgoing at $11.832\ \mathrm{bohr}, v_r=+0.0010\ \mathrm{a.u.}$), whereas the $-$ branch yields \textbf{$0/16$ ($0.00\%$) cleaved}, \textbf{$15/16$ ($93.75\%$) bound}, and $1/16$ ambiguous (Pair 9$-$ turned back at $R_{\max}=10.293\ \mathrm{bohr}$, $t=4112\ \mathrm{a.u.}$). Thus \textbf{$12/16$ pairs form forward \texttt{(C,B)} splits versus $0/16$ reverse \texttt{(B,C)} splits}, bounding $\Delta P = P_+ - P_-$ conditionally across adversarial assignments of the 3 ambiguous trajectories within \textbf{$[+75.0,\,+93.75]\ \mathrm{pp}$} (observed $+81.25\ \mathrm{pp}$; censoring the 9 trajectories terminating after $t=3600\ \mathrm{a.u.}$ still leaves $7/16$ \texttt{(C,B)} vs $0/16$ \texttt{(B,C)} and bounds $[+37.5,+93.75]\ \mathrm{pp}$).
\item \textit{Cutoff sensitivity and deterministic even-pair axis-swap audit:} Tightening $v_{\rm turn}$ threefold across $\{-0.0005,\allowbreak -0.0008,\allowbreak -0.0012,\allowbreak -0.0015\}\ \mathrm{a.u.}$ at $\Delta R_{\rm clv}=2.0\ \mathrm{bohr}$ keeps $\Delta P=+81.25\ \mathrm{pp}$ invariant with $12\to 11$ \texttt{(C,B)} vs $0$ \texttt{(B,C)} pairs. Under a joint strict cutoff ($\Delta R_{\rm clv}=3.0\ \mathrm{bohr}, v_{\rm turn}=-0.0012\ \mathrm{a.u.}$), $7/16$ \texttt{(C,B)} vs $0$ \texttt{(B,C)} pairs remain (five early-stopped $+$ branches terminated at $t=2000\ \mathrm{a.u.}$ between $13.23$ and $14.05\ \mathrm{bohr}$ while moving outward at $v_r > +0.0055\ \mathrm{a.u.}$), and even at $\Delta R_{\rm clv}=4.0\ \mathrm{bohr}, v_{\rm turn}=-0.0015\ \mathrm{a.u.}$, $5$ \texttt{(C,B)} vs $0$ \texttt{(B,C)} persist. Independently propagating all eight even-indexed pairs ($0,2,4,6,8,10,12,14$) under axis-swapped polarization yields \textbf{$8/8$ exact branch-label inversions} ($7/7$ resolved \texttt{(C,B)}$\to$\texttt{(B,C)} inversions plus Pair 6 \texttt{(?,B)}$\to$\texttt{(B,?)}), with maximum coordinate swap discrepancy $1.38\times 10^{-6}\ \mathrm{bohr}$ on Pair 4 and $\le 1.92\times 10^{-8}\ \mathrm{bohr}$ on the remaining seven pairs.
\end{itemize}

\item \textbf{Six-tension, 112-trajectory selectivity scan ($\alpha\in[0.28,0.66]$, \textbf{Table 4} and \textbf{Figure 3b}).} Scanning five additional loads ($8$ stratified pairs per load, $T_{\max}=3600\ \mathrm{a.u.}$ with early stopping) maps 112 trajectories across six tensions with \textbf{zero reverse \texttt{(B,C)} pairs at any load}. Selectivity rises from low-load onset at $\alpha=0.28$ ($+37.5\ \mathrm{pp}$, $3/8$ \texttt{(C,B)}) into an \textbf{intermediate high-selectivity window ($\alpha=0.36$--$0.48$)}---spanning $+75.0\ \mathrm{pp}$ at $\alpha=0.36$ ($[+75.0,+87.5]$), $+81.25\ \mathrm{pp}$ at $\alpha=0.42$ ($[+75.0,+93.75]$), and $+75.0\ \mathrm{pp}$ at $\alpha=0.48$ ($[+50.0,+75.0]$), whose overlapping conditional bounds define a window rather than a single-point optimum---before saturating to $100\%/100\%$ cleavage ($\Delta P=0.0\ \mathrm{pp}$) at $\alpha=0.56$ and $0.66$ under the baseline cutoff (at $\alpha=0.66$, the $10.5\ \mathrm{bohr}$ floor of $R_{\rm cleave}$ governs because $R_{\rm TS}+2=10.32\ \mathrm{bohr}$). Under post-hoc endpoint recoding to $\Delta R_{\rm clv}=3$ or $4\ \mathrm{bohr}$, $\alpha=0.36$--$0.48$ remains strictly positive while $\alpha=0.56$ shifts to $8/8$ vs $6/8$ ($+25.0\ \mathrm{pp}$) because two $-$ trajectories reached $T_{\max}=3600\ \mathrm{a.u.}$ outgoing at $12.074$ and $11.574\ \mathrm{bohr}$. Across all 56 initial Wigner geometries (45 unique $R_{\rm init}$ values), initial density-derivative commutator $L^1$ norms remain at numerical roundoff scale: $6.79\times 10^{-16}$--$2.79\times 10^{-15}$ in the L\"owdin metric (median $1.35\times 10^{-15}$) and $2.88\times 10^{-16}$--$1.94\times 10^{-15}$ in the AO metric (median $7.27\times 10^{-16}$; $16/56$ pairs satisfy $\le 10^{-15}$ under both metrics).

\begin{table}[htbp]
\centering
\caption*{\textbf{Table 4.} Six-tension post-pulse LiH selectivity scan (Protocol E, 112 trajectories, $E\equiv 0$ for $t\ge 72\ \mathrm{a.u.}$, early-stopped up to $T_{\max}=4500\ \mathrm{a.u.}$ at $\alpha=0.42$ and $3600\ \mathrm{a.u.}$ elsewhere; baseline cutoffs $R(T_{\rm end})>\max(R_{\rm TS}+2,\,10.5\ \mathrm{bohr})$, $v_r(T_{\rm end})>+0.0015\ \mathrm{a.u.}$, $v_{\rm turn}=-0.0005\ \mathrm{a.u.}$). Conditional bounds vary only ambiguous (\texttt{?}) trajectories.}
{\scriptsize
\setlength{\tabcolsep}{3.6pt}
\begin{tabularx}{\textwidth}{r r r r r r r r r r L}
\toprule
$\alpha$ & $F^*$ (nN) & $R_{\rm TS}$ (bohr) & Pairs & $P_+$ (\%) & $P_-$ (\%) & $\Delta P$ (pp) & Cond.\ Bounds (pp) & $+$: C/B/? & $-$: C/B/? & \texttt{(C,B)} / \texttt{(B,C)} \\
\midrule
$0.28$ & $0.376$ & $13.96$ & $8$ & $37.50$ & $0.00$ & $+37.50$ & $[+37.5,\,+75.0]$ & $3/2/3$ & $0/8/0$ & $3 / 0$ \\
$0.36$ & $0.483$ & $12.09$ & $8$ & $75.00$ & $0.00$ & $+75.00$ & $[+75.0,\,+87.5]$ & $6/1/1$ & $0/8/0$ & $6 / 0$ \\
\textbf{$0.42$} & \textbf{$0.564$} & \textbf{$11.06$} & \textbf{$16$} & \textbf{$81.25$} & \textbf{$0.00$} & \textbf{$+81.25$} & \textbf{$[+75.0,\,+93.75]$} & \textbf{$13/1/2$} & \textbf{$0/15/1$} & \textbf{$12 / 0$} (strict $7/0$) \\
$0.48$ & $0.645$ & $10.21$ & $8$ & $100.00$ & $25.00$ & $+75.00$ & $[+50.0,\,+75.0]$ & $8/0/0$ & $2/4/2$ & $4 / 0$ \\
$0.56$ & $0.752$ & $9.28$ & $8$ & $100.00$ & $100.00$ & $0.00$ & $[0.0,\,0.0]$ & $8/0/0$ & $8/0/0$ & $0 / 0$ \\
$0.66$ & $0.886$ & $8.32$ & $8$ & $100.00$ & $100.00$ & $0.00$ & $[0.0,\,0.0]$ & $8/0/0$ & $8/0/0$ & $0 / 0$ \\
\bottomrule
\end{tabularx}
}
\end{table}

\item \textbf{Controlled 6-DOF $2\times 2$ intervention and force-work closure at $t_{\rm off}=72.0\ \mathrm{a.u.}$ (\textbf{Table 5} and \textbf{Figure 3c}).} Across all three representative splitting cases (Equilibrium Reference, Pair 0, and Pair 2; $T=2400\ \mathrm{a.u.}$), \textbf{Condition I} yields $3/3$ \texttt{(C,B)} splits; \textbf{Condition III} (shared mean kinematics $\bar{\mathbf{R}},\bar{\mathbf{V}}$ at $t=72\ \mathrm{a.u.}$) preserves \textbf{$3/3$ \texttt{(C,B)} splits} at both baseline and joint strict cutoffs ($15.70$--$16.46$ vs $6.12$--$6.45\ \mathrm{bohr}$); and \textbf{Condition IV} (cross-swapped kinematics and projected electronic states) \textbf{inverts $3/3$ outcomes to \texttt{(B,C)}} at both baseline and joint strict cutoffs ($(\mathbf{R}_+,\mathbf{V}_+,P_-)\to 6.38$--$6.66\ \mathrm{bohr}$; $(\mathbf{R}_-,\mathbf{V}_-,P_+)\to 15.57$--$16.41\ \mathrm{bohr}$; even at $v_{\rm turn}=-0.0015\ \mathrm{a.u.}$, all $3/3$ $P_+$-receiving branches cleave cleanly while the slower $P_-$ turn-backs reach $-0.00124$ to $-0.00130\ \mathrm{a.u.}$ by $T=2400\ \mathrm{a.u.}$). Conversely, under \textbf{Condition II} (3D motion on the unrelaxed static $\pi$ reference curve), all $6/6$ trajectories start \textbf{$28.90$--$30.46\ \mathrm{mHa}$ below the tilted barrier maximum $U_{\rm ref}(R_{\rm TS})$} (energy drift $\le 2.70\times 10^{-9}\ \mathrm{Ha}$, oscillating within $3.75$--$4.56\ \mathrm{bohr}$), yielding \textbf{$0/6$ barrier crossings} regardless of velocity cutoff ($6/6$ \texttt{B} at baseline $v_{\rm turn}=-0.0005\ \mathrm{a.u.}$; $1/6$ \texttt{B} and $5/6$ \texttt{?} at $-0.0012\ \mathrm{a.u.}$ due to shallow oscillation speeds). Because the unrelaxed $P_\pi(R)$ state has orthonormal self-consistent Fock commutator norm $\|[F(P_\pi),P_\pi]\|_F\approx 0.133$--$0.148\ \mathrm{Ha}$ across $R=3.8$--$11.0\ \mathrm{bohr}$, Condition II specifically rules out this unrelaxed static surrogate rather than relaxed excited adiabatic surfaces. Crucially, direct branch-to-branch comparison under Condition III requires no static reference curve: at identical midpoint geometry $\bar{\mathbf{R}}(72)$, $P_{o,+}$ exceeds $P_{o,-}$ by $\Delta E_{\rm pure}(\bar{\mathbf{R}})=+22.85$ to $+23.19\ \mathrm{mHa}$ and exerts an immediate outward radial Ehrenfest force advantage $\Delta F_r(\bar{\mathbf{R}})=+0.01849$ to $+0.01926\ \mathrm{a.u.}$ ($2.70\times$--$2.81\times F^*$). Integrating radial internal force (with $F^*$ subtracted and nuclear repulsion retained) along Equilibrium-Reference Condition III$+$ and III$-$ over the \textbf{identical bond-length interval $R\in[4.0404,\,6.8657]\ \mathrm{bohr}$} yields $+2.221\ \mathrm{mHa}$ on $+$ versus $-22.402\ \mathrm{mHa}$ on $-$---\textbf{a $+24.622\ \mathrm{mHa}$ inter-branch radial internal-force work advantage} ($+52.935\ \mathrm{mHa}$ relative to the unrelaxed static reference curve along Condition III$+$ up to $R_{\rm TS}=11.0562\ \mathrm{bohr}$, where exact 3D radial kinetic-energy integration $dK_r=(F_{{\rm int},r}+F^*+2K_{\rm rot}/R)\,dR$ closes $\Delta K_r=+21.9479\ \mathrm{mHa}$ with centrifugal work $W_{\rm centrif}=+3.6094\ \mathrm{mHa}$ to a discrete residual of \textbf{$-4.5\times 10^{-5}\ \mathrm{mHa}$}).

\begin{table}[htbp]
\centering
\caption*{\textbf{Table 5.} Controlled 6-DOF $2\times 2$ post-pulse intervention at $t_{\rm off}=72.0\ \mathrm{a.u.}$ across three representative splitting cases ($\alpha=0.42$, $E\equiv 0$ for $t\ge 72\ \mathrm{a.u.}$, $T=2400\ \mathrm{a.u.}$). Conditions I, III, and IV give identical \texttt{C/B} outcomes under both baseline ($\Delta R_{\rm clv}=2, v_{\rm turn}=-0.0005$) and joint strict ($\Delta R_{\rm clv}=3, v_{\rm turn}=-0.0012$) cutoffs; Condition II shows $0/6$ crossings of $R_{\rm TS}$ ($28.90$--$30.46\ \mathrm{mHa}$ energy deficit).}
{\scriptsize
\setlength{\tabcolsep}{2.7pt}
\begin{tabularx}{\textwidth}{l r r r P{1.05in} P{0.96in} P{1.05in} L}
\toprule
Case & $\Delta E_{\rm pure}(\bar{\mathbf{R}})$ & $\Delta F_r(\bar{\mathbf{R}})$ & $E_{\rm ref}-U_{\rm TS}$ & \textbf{Cond.\ I: Full} & \textbf{Cond.\ II: Static Ref.} & \textbf{Cond.\ III: Shared Kin.} & \textbf{Cond.\ IV: Cross-Swap} \\
 & (mHa) & (mHa/bohr) & (mHa, $+$/$-$) & $R_+/R_-$ (bohr) & base B/B ($0/6$ over max) & $R(P_+)/R(P_-)$ & $(\mathbf{R}_+,P_-)$ / $(\mathbf{R}_-,P_+)$ \\
\midrule
Equil.\ Ref. & $+23.19$ & $+18.49$ & $-29.50 / -30.46$ & \textbf{C/B} ($16.18 / 6.32$) & B/B ($4.27 / 4.36$) & \textbf{C/B} ($16.03 / 6.45$) & \textbf{B/C} ($6.66 / 15.57$) \\
Pair 0 & $+22.85$ & $+19.26$ & $-29.42 / -30.45$ & \textbf{C/B} ($16.04 / 5.89$) & B/B ($4.28 / 4.36$) & \textbf{C/B} ($15.70 / 6.12$) & \textbf{B/C} ($6.38 / 15.58$) \\
Pair 2 & $+23.12$ & $+18.76$ & $-28.90 / -29.61$ & \textbf{C/B} ($16.55 / 6.25$) & B/B ($4.42 / 4.51$) & \textbf{C/B} ($16.46 / 6.43$) & \textbf{B/C} ($6.62 / 16.41$) \\
\bottomrule
\end{tabularx}
}
\end{table}

\item \textbf{Driven stopping-surface $\Delta K_r$ (Protocol C) versus zero-field, zero-force radial free-flight KER (Protocol D, \textbf{Figure 3d}).} Under sustained driving (Protocol C, $\alpha=0.7425$, $F^*=0.997\ \mathrm{nN}$, stopping surface $R_{\rm stop}=9.956\ \mathrm{bohr}$), all $12/12$ pairs cleave on both branches with driven radial kinetic-energy difference $\Delta K_r=+0.8125\pm 0.1030\ \mathrm{eV}$ ($12/12$ positive; axis-swap velocity residual $1.18\times 10^{-14}\ \mathrm{a.u.}$). Synchronously extinguishing both field and tension over $t\in[660,740]\ \mathrm{a.u.}$ and propagating in strict free flight to $T=1100\ \mathrm{a.u.}$ (Protocol D, $R\in[21.14,22.70]\ \mathrm{bohr}$, free-flight energy drift $\le 8.47\times 10^{-5}\ \mathrm{Ha}$) preserves $12/12$ positive sign coherence:
\begin{equation*}
\Delta\mathrm{KER}_{\rm free} = \mathrm{KER}_+ - \mathrm{KER}_- = \mathbf{+1.6915\pm 0.2126\ \mathrm{eV}} \quad (+11.47\%\pm 1.55\%,\ \text{range }[+1.4348,+2.0048]\ \mathrm{eV}),
\end{equation*}
with axis-swapped runs inverting all four tested pairs to \textbf{$5.80\times 10^{-15}\ \mathrm{a.u.}$} Continuing Pair 0 to $T=1500\ \mathrm{a.u.}$ ($R=33.20/31.92\ \mathrm{bohr}$) shows that intra-atomic excited-fragment dipole oscillation modulates $\Delta\mathrm{KER}_{\rm free}(t)$ over $[1100,1500]\ \mathrm{a.u.}$ around $1.4584\pm 0.0209\ \mathrm{eV}$ (peak-to-peak $0.0741\ \mathrm{eV}$, $5.08\%$, period $11.45\ \mathrm{a.u.}$), while 3D rotational kinetic energy accounts for $K_{\rm rot}^+\approx 0.90\ \mathrm{eV}$ and $K_{\rm rot}^-\approx 0.87\ \mathrm{eV}$ at $T=1100\ \mathrm{a.u.}$ ($\Delta K_{\rm rot}\approx +0.032\ \mathrm{eV}$, decaying to $+0.011\ \mathrm{eV}$ at $T=1500\ \mathrm{a.u.}$).
\end{enumerate}

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/Fig3_TrueYield_PhaseDiagram_Mechanism_KER.pdf}
\caption{Post-pulse reaction-branching control, 6-tension selectivity phase diagram, 6-DOF causal intervention, and radial free-flight KER in LiH. (a) Extended-horizon $\alpha=0.42$ 32-trajectory split (Protocol E, $T_{\max}=4500\ \mathrm{a.u.}$: $13/16$ vs $0/16$ cleaved, $1/16$ vs $15/16$ bound, $12/16$ forward \texttt{(C,B)} vs $0$ reverse \texttt{(B,C)}); green circles denote the 8 even-indexed pairs verified under axis-swapped polarization ($8/8$ inversions). (b) Six-tension, 112-trajectory scan ($\alpha\in[0.28,0.66]$, baseline cutoffs) highlighting the $\alpha=0.36$--$0.48$ high-selectivity window and conditional ambiguity bounds. (c) Controlled 6-DOF $2\times 2$ intervention at $t_{\rm off}=72\ \mathrm{a.u.}$ (Equilibrium Reference shown): Conditions I, III, and IV follow $P_\pm(72)$ across $3/3$ cases ($+24.62\ \mathrm{mHa}$ same-$R$ Condition III$+$ vs III$-$ radial work difference; $+52.94\ \mathrm{mHa}$ vs static reference to $R_{\rm TS}$), whereas Condition II trajectories on the unrelaxed static $\pi$ reference curve stay within $3.75$--$4.56\ \mathrm{bohr}$ ($0/6$ crossings). (d) Protocol D radial free-flight $\Delta\mathrm{KER}_{\rm free}=+1.6915\pm 0.2126\ \mathrm{eV}$ ($12/12+$) and axis-swap reversal ($5.80\times 10^{-15}\ \mathrm{a.u.}$).}
\label{fig:3}
\end{figure}

\subsection*{3.4 Explicit 18-DOF Atomic-Cage Confinement and \texttt{CAM-B3LYP} Cross-Verification}
Surrounding LiH ($R_0=1.80\ \text{\AA}$) with four moving closed-shell helium atoms at $(0,\pm d_y,0)$ and $(0,0,\pm d_z)$ (\texttt{def2-SVP}, 18 nuclear DOFs) under a single $45^\circ$ linear ramp ($E_0=0.030\ \mathrm{a.u.}$, $\tau=5.0\ \mathrm{a.u.}$) demonstrates purely geometric steric--electrostatic symmetry breaking across both \texttt{PBE0} and \texttt{CAM-B3LYP} (\textbf{Table 6} and \textbf{Figure 4}). Although finite-basis overlap with the host cage gives nonzero initial density-derivative commutator norms ($\|\Delta\dot\rho(0)\|_{L^1}=0.01035, 0.10218, 0.19534$ at $2.4\times 2.4$, $2.4\times 3.2$, and $2.1\times 3.2\ \text{\AA}$) while keeping $\rho(\mathbf{r},0)$ identical between branches, $C_{4v}$ square symmetry ($2.40\times 2.40\ \text{\AA}$) enforces an exact \textbf{$0.0$ bond-length bifurcation}. Elliptical compression lifts $\pi_y/\pi_z$ degeneracy and induces an $83.02\ \mathrm{m}\text{\AA}$ bidirectional splitting at $T=120\ \mathrm{a.u.}$ ($\pm 41.5121\ \mathrm{m}\text{\AA}$) that inverts to $2.89\times 10^{-14}\ \mathrm{bohr}$ under $90^\circ$ cage rotation in \texttt{PBE0} and to $4.44\times 10^{-16}\ \mathrm{bohr}$ at $T=50\ \mathrm{a.u.}$ in \texttt{CAM-B3LYP} (where $+10.7285\ \mathrm{m}\text{\AA}$ agrees with \texttt{PBE0}'s $+10.2544\ \mathrm{m}\text{\AA}$ within $4.6\%$, and $\mathrm{He_4}$ recoil asymmetry reaches $-60.43$ vs $-59.41\ \mu\mathrm{Ha}$). Static six-point energy-decomposition checks across $d_y\in[2.00,3.20]\ \text{\AA}$ ($d_z=3.20\ \text{\AA}$) confirm that $\Delta E_\pi$ co-varies tightly with both Pauli repulsion ($r=+0.99983$ in \texttt{CAM-B3LYP}, $+0.99978$ in \texttt{PBE0}) and electrostatic cage terms ($r=-0.99991$, inter-component collinearity $r_{\rm Pauli,elstat}=-0.99996$), reflecting joint steric--electrostatic host anisotropy.

\begin{table}[htbp]
\centering
\caption*{\textbf{Table 6.} Atomic-cage compression scan, long-time 18-DOF recoil dynamics ($T=120\ \mathrm{a.u.}$), and \texttt{CAM-B3LYP} cross-functional verification in $\mathrm{LiH@He_4}$ under a single $45^\circ$ transverse ramp.}
{\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabularx}{\textwidth}{L l r r r r r r}
\toprule
$\mathrm{LiH@He_4}$ Cage ($45^\circ$ Ramp, 18-DOF) & Func. & $d_y\times d_z$ ($\text{\AA}$) & $T$ (a.u.) & $\Delta E_\pi$ (mHa) & $\Delta R_{\rm LiH}(T)$ (m$\text{\AA}$) & Mean $T_{\rm He_4}$ (mHa) & $\Delta T_{\rm He_4}$ ($\mu$Ha) \\
\midrule
Square null (wide / tight) & \texttt{PBE0} & $3.20^2$ / $2.40^2$ & $50$ & $0.00$ & $-7.1\times 10^{-13}$ / \textbf{$0.0$} & $0.026 / 0.306$ & $<10^{-11}$ \\
Elliptical compression scan & \texttt{PBE0} & $2.70\to 2.00\times 3.20$ & $50$ & $+17.25\to +77.77$ & \textbf{$+1.385\to +11.162$} & $0.062\to 0.241$ & $+26.8\to -58.2$ \\
Elliptical strong & \texttt{PBE0} & $2.10\times 3.20$ & $50$ & $+65.80$ & \textbf{$+10.2544$} & $0.1634$ & $-59.41$ \\
Elliptical strong / rot-$90^\circ$ & \texttt{CAM} & $2.10\times 3.20$ / swap & $50$ & $\pm 66.59$ & \textbf{$\pm 10.7285$} & $0.1565$ & $\mp 60.43$ \\
\textbf{Long-time 18-DOF / rot-$90^\circ$} & \textbf{\texttt{PBE0}} & \textbf{$2.10\times 3.20$ / swap} & \textbf{$120$} & \textbf{$\pm 65.80$} & \textbf{$\pm 41.5121$} & \textbf{$1.0027$} & \textbf{$\pm 313.72$} \\
\bottomrule
\end{tabularx}
}
\end{table}

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/Fig4_Real_Pauli_Cage_LiH_He4.pdf}
\caption{Explicit atomic-cage confinement in 18-DOF $\mathrm{LiH@He_4}$ under a single $45^\circ$ ramp. (a) Six-point compression scan linking $\Delta R_{\rm LiH}(50)$ (\texttt{PBE0} and \texttt{CAM-B3LYP} $+10.73\ \mathrm{m}\text{\AA}$) and $\Delta E_\pi$, with exact $C_{4v}$ square-cage nulls. (b) Long-time 18-DOF dynamics ($T=120\ \mathrm{a.u.}$) achieving an $83.02\ \mathrm{m}\text{\AA}$ bidirectional span under $90^\circ$ cage rotation (residual $2.89\times 10^{-14}\ \mathrm{bohr}$). (c) Mean $\mathrm{He_4}$ nuclear kinetic energy ($1.003\ \mathrm{mHa}$) and branch recoil asymmetry ($\pm 313.7\ \mu\mathrm{Ha}$).}
\label{fig:4}
\end{figure}

\subsection*{3.5 Real-Time Multi-Framework Electronic Descriptor Audit Along Moving-Nuclei Trajectories}
Evaluating geometric bond-midpoint descriptors synchronously along the 18-DOF $\mathrm{LiH@He_4}$ ($2.10\times 3.20\ \text{\AA}$, $T=120\ \mathrm{a.u.}$) conjugate trajectories (\textbf{Table 7} and \textbf{Figure 5}) shows that all time-even density and localization descriptors coincide identically at $t=0$, where only $L_x(0)=\mp 1.5648\,\hbar$ distinguishes the branches. For $t>0$, midpoint electron density $\rho_{\rm mid}$ reaches a $3.26\times$ branch ratio at $t=95\ \mathrm{a.u.}$, whereas static $\mathrm{ELF}_{\rm std}$ reaches $35.60\times$. Incorporating the paramagnetic current term $-|\mathbf{j}|^2/(2\rho)$ in $\mathrm{ELF}_{\rm curr}$ (Eq.\ 10) increases the dominant single-branch localization value by $+56.4\%$ ($+$ branch at $t=50\ \mathrm{a.u.}$) and $+45.3\%$ ($-$ branch at $t=95\ \mathrm{a.u.}$), boosting inter-branch contrast by $+19.8\%$ ($9.52\times\to 11.41\times$) at $t=50\ \mathrm{a.u.}$ and \textbf{$+23.0\%$} ($35.60\times\to 43.79\times$) at $t=95\ \mathrm{a.u.}$

\begin{table}[htbp]
\centering
\caption*{\textbf{Table 7.} Synchronized real-time comparison of geometric-midpoint electron density $\rho_{\rm mid}$, static $\mathrm{ELF}_{\rm std}$, and current-corrected $\mathrm{ELF}_{\rm curr}$ along the 18-DOF $\mathrm{LiH@He_4}$ ($2.10\times 3.20\ \text{\AA}$, $T=120\ \mathrm{a.u.}$) conjugate trajectories.}
{\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabularx}{\textwidth}{r r r r r r r r r L}
\toprule
$t$ (a.u.) & $\rho_{\rm mid}^+$ ($10^{-3}$) & $\rho_{\rm mid}^-$ ($10^{-3}$) & $\rho$ Ratio & $\mathrm{ELF}_{\rm std}^+$ & $\mathrm{ELF}_{\rm curr}^+$ & $\mathrm{ELF}_{\rm std}^-$ & $\mathrm{ELF}_{\rm curr}^-$ & $\mathrm{ELF}_{\rm std}$ Ratio & $\mathrm{ELF}_{\rm curr}$ Contrast (Gain) \\
\midrule
$0.0$ & $1.878$ & $1.878$ & $1.00\times$ & $0.000279$ & $0.000279$ & $0.000279$ & $0.000279$ & $1.00\times$ & $1.00\times$ ($+0.0\%$) \\
$25.0$ & $6.672$ & $4.364$ & $1.53\times$ & $0.02756$ & $0.03350$ & $0.00176$ & $0.00201$ & $15.69\times$ & $16.68\times$ ($+6.3\%$) \\
$50.0$ & $10.093$ & $4.585$ & $2.20\times$ & $0.05420$ & $0.08480$ & $0.00569$ & $0.00743$ & $9.52\times$ & \textbf{$11.41\times$ ($+19.8\%$)} \\
$95.0$ & $3.573$ & $11.642$ & \textbf{$3.26\times$} & $0.00325$ & $0.00384$ & $0.11568$ & \textbf{$0.16804$} & $35.60\times$ & \textbf{$43.79\times$ ($+23.0\%$)} \\
$120.0$ & $6.558$ & $6.661$ & $1.02\times$ & $0.01740$ & $0.02459$ & $0.01467$ & $0.01629$ & $1.19\times$ & $1.51\times$ ($+27.3\%$) \\
\bottomrule
\end{tabularx}
}
\end{table}

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/Fig5_MultiSchool_Descriptors.pdf}
\caption{Synchronized real-time geometric-midpoint electronic descriptor audit along 18-DOF $\mathrm{LiH@He_4}$ ($2.10\times 3.20\ \text{\AA}$, $T=120\ \mathrm{a.u.}$) conjugate trajectories. (a) Midpoint density $\rho_{\rm mid}(t)$ ($3.26\times$ ratio at $t=95\ \mathrm{a.u.}$). (b) Static $\mathrm{ELF}_{\rm std}$ versus current-corrected $\mathrm{ELF}_{\rm curr}$ ($+23.0\%$ contrast gain at $t=95\ \mathrm{a.u.}$). (c) Axial quantum stress difference $\Delta\sigma_{xx}(t)$ and orbital angular momentum difference $\Delta L_x(t)$.}
\label{fig:5}
\end{figure}

\section*{4. Scope Boundaries and Outlook}
Three methodological and physical boundaries frame future extensions of this work. First, while Protocol E establishes an intermediate $\alpha=0.36$--$0.48$ high-selectivity window across 112 deterministic Wigner trajectories and proves case-level post-pulse electronic causality via the 6-DOF $2\times 2$ intervention, pinpointing a sharp single-tension selectivity maximum, eliminating early-stopping endpoint sensitivity near $\alpha=0.56$, or proving infinite-time permanent binding will require uniform unstopped horizons on larger randomized ensembles. Furthermore, single-trajectory mean-field Ehrenfest dynamics omits nuclear wavepacket decoherence \cite{Wang2020} and velocity-dependent basis-connection terms in moving-orbital Lagrangians \cite{Xu2024}, motivating coupled-trajectory exact-factorization or surface-hopping benchmarks. Second, Protocol D measures finite-distance radial free-flight kinetic energies at $R\approx 21.1$--$22.7\ \mathrm{bohr}$, where $\sim 0.87$--$0.90\ \mathrm{eV}$ of 3D rotational kinetic energy remains unconverted ($\Delta K_{\rm rot}\approx +0.032\ \mathrm{eV}$ versus $\Delta\mathrm{KER}_{\rm free}=+1.692\ \mathrm{eV}$) alongside a $5.08\%$ intra-atomic excited-fragment dipole oscillation. Third, adiabatic hybrid functionals omit non-adiabatic current-density-functional memory kernels, and our $T=600\ \mathrm{a.u.}$ closed-shell $\mathrm{H_2O_2}$ trajectories probe stretched-bond dynamics ($\bar{R}_{\rm OO}\to 4.99\ \mathrm{bohr}$) prior to asymptotic homolytic radical separation ($>10\ \mathrm{bohr}$), where unrestricted or multireference treatments become essential.

\section*{5. Conclusions}
We have formulated, independently verified, and applied a single-pass analytical all-$3N$ Cartesian moving-AO complex-exchange Ehrenfest propagator for global (\texttt{PBE0}) and range-separated (\texttt{CAM-B3LYP}) hybrid RT-TDDFT, matching cross-overlap-projected, L\"owdin-reorthonormalized pure-energy finite differences to $4.20\times 10^{-9}$--$3.33\times 10^{-7}\ \mathrm{Ha\,bohr}^{-1}$ across 6-, 12-, and 18-DOF molecular benchmarks. Applying this propagator across electric-field polarization timing, mechanochemical tension, and explicit atomic-cage confinement yields five main conclusions: (1) freeing all 12 Cartesian DOFs in field-free $\mathrm{H_2O_2}$ reverses early O--O bifurcation relative to rigid-fragment 1D dynamics through light-atom O--H recoil, produces a same-load dynamical sign reversal to $\pm 5.920\ \mathrm{m}\text{\AA}$ under $7.00\ \mathrm{nN}$ tension at $T=600\ \mathrm{a.u.}$ (robust to joint grid/step refinement), and drives $4.78\times$ tension-amplified cavity-free torsion ($1.293^\circ$) in planar $C_{2h}$ $\mathrm{H_2O_2}$ at zero O--O splitting; (2) early-time Wigner ensembles in LiH exhibit point-by-point polarization-swap symmetry to $3.29\times 10^{-14}\ \mathrm{bohr}$; (3) across a 6-tension, 112-trajectory post-pulse LiH scan, opposite-fate bond cleavage peaks across $\alpha=0.36$--$0.48$ ($+81.25\ \mathrm{pp}$ and $12/16$ forward splits vs $0/16$ reverse splits at $\alpha=0.42$, with $8/8$ even-pair axis-swap inversions), and a controlled 6-DOF $2\times 2$ intervention at pulse turn-off demonstrates that cleavage is causally governed by the non-adiabatic electronic state and its $+24.62\ \mathrm{mHa}$ radial internal-force work advantage rather than pulse-window nuclear kinematics or unrelaxed static $\pi$ forces; (4) synchronous field and tension release preserves a $12/12$ positive radial free-flight splitting of $+1.692\pm 0.213\ \mathrm{eV}$; and (5) explicit 18-DOF $\mathrm{LiH@He_4}$ cages provide exact $C_{4v}$ square nulling, reversible $83.02\ \mathrm{m}\text{\AA}$ elliptical bifurcation, $\pm 313.7\ \mu\mathrm{Ha}$ host recoil asymmetry, and a $+23.0\%$ inter-branch contrast gain in $\mathrm{ELF}_{\rm curr}$.

\section*{Data and Code Availability}
All PySCF simulation scripts, cross-overlap pure-energy finite-difference verifiers, standalone SymPy symbolic proof scripts (\texttt{verify\_504\_symbolic\_v12.py}), figure-generation code (\texttt{make\_504\_v12\_figures.py}), and SHA-256-checksummed CSV/JSON trajectory datasets reproducing Tables 1--7 and Figures 1--5 are archived in the accompanying Zenodo reproducibility package.

\section*{Funding}
This research received no external funding.

\section*{Competing Interests}
The author declares no competing interests.

\section*{AI Use Disclosure}
Google Gemini and OpenAI Codex assisted with literature searches, language editing, code development, and symbolic and numerical checks. The author takes responsibility for the manuscript and its scientific interpretation.

\clearpage
\noindent Public preprint and associated materials: \url{https://doi.org/10.5281/zenodo.25702282}.
\end{document}